\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.94in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Bond point-to-set correlations and spin-glass order in two dimensions},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, point-to-set correlation, mutual information}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Ent}{H}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Bond point-to-set correlations and\\spin-glass order in two dimensions}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 11, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25114959}\end{center}

\begin{abstract}
How much can the spins on the boundary of a square tell us about the bonds in its interior? In the two-dimensional Edwards--Anderson model we sum the variances of the conditional bond means on a central square of side $r$, given the equilibrium spins on the boundary of a square of side $3r$. We prove that a disorder and spatial average of order $O(r\log r\log\log r)$ on dyadic scales would imply vanishing mean squared site overlap. The criterion uses a first moment and allows both Gaussian and symmetric unit couplings. For Gaussian disorder the same test can be made using only the conditional mutual information between the two outgoing couplings at each site. For unit signs a comparison holds using all incident pairs. Finally, a deterministic layered sign assignment gives an equilibrium response of order at least $r^2/\log r$ at sufficiently low fixed temperature. The required bound after averaging independent disorder remains open.
\end{abstract}

\section{Introduction}

At fixed disorder take two independent Gibbs samples. Their site overlap is the spatial average of $\sigma_x^1\sigma_x^2$. Global spin-flip symmetry makes its expectation zero even if this product stays correlated over macroscopic distances. We ask how much information about a local spin product must then reach distant spins. Our setting is the nearest-neighbor Edwards--Anderson model on free squares, at zero field and fixed inverse temperature $0<\beta<\infty$. The couplings are independent standard Gaussians or independent fair signs. By absence of order we mean that the disorder-averaged second moment of the site overlap tends to zero as the square grows.

\paragraph{An equilibrium boundary test.}
Fix the disorder. Sample the spins from their Gibbs law and reveal the outermost layer of a square of side $3r$. For a central bond, predict the product of its endpoint spins by its conditional mean given that layer. The variance of this prediction measures the improvement in mean squared error over knowing the disorder alone. This is a quadratic point-to-set correlation in the sense of Montanari and Semerjian \cite[Eq.~(14)]{MS}, applied to a two-site observable. We tile by disjoint central $r$-squares, keeping those with the larger square inside the system. In each central square we sum over the up and right bonds from every site, then average over disorder and locations. Write $\tau_r$ for the upper limit of this average as the surrounding system grows. The revealed spins have their actual equilibrium distribution in that system.

Our first result is the implication
\[
 \sum_{j\ge0}\frac{1}{1+\tau_{2^j}/2^j}=\infty
 \quad\Longrightarrow\quad \text{absence of order}.
\]
In particular, a bound of order $r\log r\log\log r$ suffices on dyadic scales. The criterion requires no maximization over boundary conditions and no second moment of the sum of variances. We do not prove the required growth estimate at low temperature.

\paragraph{From cuts to conditional means.}
In earlier work \cite{Site} we used changes of couplings on separating cuts to relate site overlap to ordinary bond covariances. We retain the directional tests on cuts but change what is measured. For a distant spin pair, form a weighted sum of centered bond products on an annulus about one endpoint. Project each product onto the spins of a surrounding square rim. By the Gibbs property this preserves its covariance with the spin pair. Averaged over disorder, the covariance with this test controls the absolute spin correlation. The important step comes when two annuli have very different radii. We can project the inner sum again, this time using boxes at the scale of the outer annulus. Now it is the outer test that lies outside every new box. Given each rim, its interior spins are independent of that test, even if the box contains the central spin. This preserves the covariance between tests. Counting possible centers for each inner bond gives a summable factor in the ratio of the scales. Weighting each test inversely to its variance bound gives the reciprocal sum above.

\paragraph{How the disorder becomes dependent.}
There is a second way to measure the response. Leave two couplings random, reveal all other couplings, and observe the spin rim. Initially the two remaining couplings are independent. Measure their dependence after the observation by conditional mutual information, averaged over everything revealed. For Gaussian disorder it suffices to use just the bonds going up and right from the same site. Their conditional mutual information is comparable, up to constants depending on $\beta$, to the sum of their two averaged point-to-set correlations. The proof uses a detour through the other edges of an elementary square. For signs, sum over the six pairs in each four-edge star. A local spin flip shows this sum is comparable to the total averaged response of the four incident bonds. The same tiling and Gibbs observation are used throughout.

\paragraph{Why the average matters.}
For a deterministic assignment of unit signs we exhibit a much larger response even under the free Gibbs measure of the $3r$-square itself. Wide ferromagnetic bands meet along seams of alternating signs. A product of spins across a seam deep inside the box can be predicted from the ends of the bands. The resulting sum is at least $c_\beta r^2/\log r$ for fixed $\beta\ge512$ and all sufficiently large $r$. A gauge transformation puts the interactions in the classical layered family studied by Wolff, Hoever and Zittartz \cite{WHZ}. Here the layer width grows logarithmically with the box size. The example rules out the $O(r\log r\log\log r)$ bound uniformly over sign assignments. Its probability, even including all gauge copies, is exponentially small in the area under the independent sign law.

\section{The first-moment criterion}\label{sec:first}

Write $\Lambda_L=\{1,\ldots,L\}^2$, $V=L^2$, and orient the nearest-neighbor edges to the right and upwards. Let $X_e=\sigma_x\sigma_y$ for $e=xy$. Use $\mu=\mu_J$ for Gibbs expectation at fixed disorder, with
\[
 \mu_J(\sigma)=\frac{1}{Z_J}\exp\Big(\beta\sum_e J_e X_e\Big),
 \qquad \sigma\in\{-1,1\}^{\Lambda_L}.
\]
Write $\E$ for disorder expectation. For two conditionally independent replicas define
\[
 R=\frac1V\sum_{x\in\Lambda_L}\sigma_x^1\sigma_x^2,\qquad
 P_L=\frac1{V^2}\sum_{a,b\in\Lambda_L}\E|\mu(\sigma_a\sigma_b)|.
\]
Then
\begin{equation}\label{eq:overlap}
 P_L^2\le \E\mu^{\otimes2}(R^2)
 =\frac1{V^2}\sum_{a,b}\E\mu(\sigma_a\sigma_b)^2\le P_L .
\end{equation}

Tile the lattice by translates $A$ of $\{1,\ldots,r\}^2$ by $r\mathbb Z^2$. Write $Q_A$ for the corresponding translate of $\{1-r,\ldots,2r\}^2$. Keep only tiles with $Q_A\subseteq\Lambda_L$. Let $U_A$ consist of the spins on the outermost layer of $Q_A$ and $I_A$ the $2r^2$ edges with tails in $A$. Define
\begin{equation}\label{eq:thermal}
\begin{aligned}
 t_{A,e}(J)&=\Var_\mu\big(\mu(X_e\mid U_A)\big),&
 T_A(J)&=\sum_{e\in I_A}t_{A,e}(J),\\
 \tau_{r,L}&=\frac{r^2}{V}\sum_A\E T_A,&
 \tau_r&=\limsup_{L\to\infty}\tau_{r,L}.
\end{aligned}
\end{equation}
The factor $r^2/V$ corresponds to counting omitted tiles as zero up to the incomplete edges of the tiling. In particular $\tau_{r,L}\le 2r^2$. At fixed $r$ the weight of omitted tiles tends to zero. The conditional mean is computed in a pinned box, but the probabilities of the pins come from the full square.

\begin{theorem}\label{thm:main}
Let $r_j=2^j$, $s_j=16r_j$. For a finite nonempty set $\mathcal D$ of nonnegative indices of the same parity, put $M=\max\mathcal D$ and
\[
 h_j=1+\tau_{r_j,L}/r_j,\qquad Z=\sum_{j\in\mathcal D} h_j^{-1}.
\]
Then, for either coupling law,
\begin{equation}\label{eq:finite}
 P_L^2\le C\frac{s_M}{L}+\frac{C_\beta}{Z}.
\end{equation}
Consequently,
\begin{equation}\label{eq:test}
 \sum_{j\ge0}\frac{1}{1+\tau_{2^j}/2^j}=\infty
 \quad\Longrightarrow\quad
 \lim_{L\to\infty}\E\mu^{\otimes2}(R^2)=0 .
\end{equation}
\end{theorem}

Here and below constants denoted by $C$ are absolute and may change between occurrences. A subscript indicates permitted dependence. The theorem gives a necessary growth condition for order even on a subsequence. If the disorder-averaged second moment of the overlap stays bounded below by a positive constant there, the series must converge with the inner upper limits restricted to that subsequence. The example $\tau_{2^j}=O(2^j(1+j)\log(2+j))$ gives divergence by the integral test.

\subsection{Separating cuts}

We recall the cut estimate used in \cite{Site}, with a proof to fix the normalization. For vertices $a,b$ write $F=\sigma_a\sigma_b$, $m_e=\mu X_e$ and $u_e=\Cov_\mu(F,X_e)$. All norms on edge vectors are Euclidean.

\begin{lemma}\label{lem:cut}
If $S$ is the edge boundary of a set containing $a$ but not $b$, then
\[
 \E|\mu F|\le A_\beta\,\E\|u_S\|_2,\qquad
 A_\beta=
 \begin{cases}
 \beta\sqrt{\pi/2}&\text{for Gaussians},\\
 (\pi/2)(e^{4\beta}-1)/4&\text{for signs}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Fix all couplings off $S$. As a function $f$ of the remaining couplings, $\mu F$ is odd under their simultaneous negation. Indeed one can flip the spins on the side containing $a$. For standard Gaussian vectors $x,y$ on $S$, independent of each other, rotate from $x$ to $-x$ along $x_\theta=x\cos\theta+y\sin\theta$. The velocity at each $\theta$ is standard Gaussian independent of $x_\theta$. Thus
\[
 2\E|f(x)|\le\int_0^\pi \E|\nabla f(x_\theta)\cdot\dot x_\theta|\,d\theta
 =\pi\sqrt{2/\pi}\,\E\|\nabla f(x)\|_2.
\]
The derivative in coordinate $e$ is $\beta u_e$.

For signs we use the $L^1$ cube inequality with the constant of Ben Efraim and Lust-Piquard \cite{BELP}. Let $D_e f$ be half of $f$ minus its value with sign $e$ flipped, and put $g=\operatorname{sgn} f$, zero at zero. Write $T_\rho g(x)=\E_\xi g(x\xi)$ for independent signs $\xi_e$ of mean $\rho$. Since $f$ has mean zero, orthogonality of the Walsh characters gives
\[
 \E|f|=\int_0^1\E\sum_{e\in S}D_e f\,D_e T_\rho g\,\frac{d\rho}{\rho}.
\]
Each nonconstant character on a set of size $k$ contributes the multiplier $\int_0^1 k\rho^{k-1}d\rho=1$. Also
\[
 D_e T_\rho g(x)=\frac{\rho}{1-\rho^2}\E_\xi[(\xi_e-\rho)g(x\xi)].
\]
Bessel's inequality for the standardized centered signs gives $\|D T_\rho g(x)\|_2\le \rho/\sqrt{1-\rho^2}$. Integration yields $\E|f|\le(\pi/2)\E\|D f\|_2$. Reweighting the Gibbs law by $\exp(-2\beta J_e X_e)$ gives
\[
 |D_e f|=\frac{|\sinh(2\beta J_e)u_e|}
 {2(\cosh(2\beta J_e)-m_e\sinh(2\beta J_e))}
 \le \frac{e^{4\beta}-1}{4}|u_e|.
\]
Averaging the fixed couplings proves the lemma.
\end{proof}

\subsection{Projection and the use of two scales}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Call an ordered pair $(a,b)$ good if $a$ is at distance at least $4s_M$ from the boundary and $\|a-b\|_\infty>4s_M$. All distances in this proof are in the sup norm. Bad pairs have fraction at most $Cs_M/L$, by counting the boundary strip and then the box around $a$, using the trivial bound one when necessary. Write $[G]$ for $V^{-2}\sum_{(a,b)\ \mathrm{good}}\E G$, without renormalizing by the fraction of good pairs.

Fix a good pair. Let $S_k$ consist of the edges crossing from radius $k-1$ to radius $k$ about $a$. For $i\in\mathcal D$ let $B_i$ be the union of the cuts $S_k$ for $s_i\le k<2s_i$. On each such cut put
\[
 \lambda_{i,S_k}=\frac{u_{S_k}}{s_i\|u_{S_k}\|_2},
\]
with zero vector in case of zero denominator. These coefficients depend on the pair and the disorder and are fixed during thermal averaging. In particular $\sum_{e\in B_i}\lambda_{i,e}^2\le 1/s_i$. For $i\le j$ define
\begin{align*}
 W_i&=\sum_{e\in B_i}\lambda_{i,e}(X_e-m_e),\\
 W_{i\to j}&=\sum_{A\text{ at scale }r_j}
       \sum_{e\in B_i\cap I_A}\lambda_{i,e}\big(\mu(X_e\mid U_A)-m_e\big),
       \qquad Y_i=W_{i\to i}.
\end{align*}
All boxes needed here are retained. Each site of a box $Q_A$ is at distance at most $2r_j$ from any of its core tails.

Given $U_A$, the strict interior of $Q_A$ and the exterior are independent. For $e\in I_A$ both endpoints lie in $Q_A$, including at $r_j=1$. Thus for any observable $G$ measurable off the strict interior,
\[
 \Cov_\mu(X_e,G)=\Cov_\mu(\mu(X_e\mid U_A),G).
\]
We use this identity term by term. We need no independence of the rims. At its own scale each contributing box avoids $a,b$, so
\begin{equation}\label{eq:preserve}
 \Cov_\mu(F,Y_i)=\Cov_\mu(F,W_i)
       =\frac1{s_i}\sum_{s_i\le k<2s_i}\|u_{S_k}\|_2.
\end{equation}

Suppose $i<j$. The parity restriction gives $s_i\le s_j/4$. The rim spins used in $Y_j$ have radii at least $s_j-1-2r_j$. On the other hand, the boxes for $W_{i\to i}$ and $W_{i\to j}$ lie within radius $2s_i+2r_j\le 5s_j/8$. The two regions are disjoint. Apply the same identity, now with $G=Y_j$, to obtain
\begin{equation}\label{eq:reproject}
 \Cov_\mu(Y_i,Y_j)=\Cov_\mu(W_i,Y_j)=\Cov_\mu(W_{i\to j},Y_j).
\end{equation}
We make no claim that $W_{i\to j}$ still has the covariance in \eqref{eq:preserve}.

Apply Cauchy--Schwarz over all contributing edges, then take thermal expectation. This gives
\[
 \Var_\mu(W_{i\to j})\le \frac1{s_i}
   \sum_{A\text{ at scale }r_j}\sum_{e\in B_i\cap I_A}t_{A,e}.
\]
For each fixed edge at most $Cs_i^2$ centers $a$ can put it in $B_i$. The second vertex $b$ has at most $V$ choices. Keeping the intersection with $B_i$ until after this count gives
\begin{equation}\label{eq:sumvar}
 [\Var_\mu(W_{i\to j})]\le C\frac{s_i}{r_j^2}\tau_{r_j,L}
 \le C'2^{i-j}h_j.
\end{equation}
In particular $[\Var_\mu(Y_j)]\le C'h_j$. By \eqref{eq:reproject} and two applications of Cauchy--Schwarz,
\[
 [|\Cov_\mu(Y_i,Y_j)|]\le C2^{(i-j)/2}h_j \qquad (i\le j),
\]
including the diagonal by \eqref{eq:sumvar}.

Choose $p_i=1/(Zh_i)$ for $i\in\mathcal D$. Lemma~\ref{lem:cut} and \eqref{eq:preserve} give
\[
 [|\mu F|]\le A_\beta\Big[\Cov_\mu\Big(F,\sum_i p_iY_i\Big)\Big].
\]
Since $\Var_\mu F\le1$, the square of the right hand side is bounded by
\[
 A_\beta^2\Big[\Var_\mu\Big(\sum_i p_iY_i\Big)\Big]
 \le C_\beta\sum_{i\le j}p_i p_j2^{(i-j)/2}h_j
 \le C'_\beta/Z .
\]
For the last inequality use $p_j h_j=1/Z$ and sum the geometric series over $j\ge i$ first. Restoring bad pairs and using that their squared fraction is at most their fraction proves \eqref{eq:finite}.

For \eqref{eq:test}, take a parity on which the series diverges. First take the upper limit in $L$ with a finite set of those indices, using that $\liminf_L Z$ dominates the corresponding sum with $\tau_{r_j}$ in place of $\tau_{r_j,L}$. Then exhaust the indices of that parity and apply \eqref{eq:overlap}.
\end{proof}

\section{Information in a pair of couplings}\label{sec:pair}

For this section let the graph be any finite subgraph of the square lattice with free spins, zero field and the same disorder law. Let $U$ be the spins on an arbitrary fixed set of vertices. Sample $J$ first and then $U$ from the Gibbs measure at $J$. Write $J_{-B}$ for the couplings outside an edge set $B$ and abbreviate a singleton by its element. With natural logarithms define
\begin{align}
 t_e(J)&=\Var_\mu\big(\mu(X_e\mid U)\big),\qquad a_e=\E t_e,\nonumber\\
 F_e&=I(J_e;U\mid J_{-e}),\qquad
 C_{ef}=I(J_e;J_f\mid J_{-\{e,f\}},U),\quad e\ne f. \label{eq:cost}
\end{align}
Conditional mutual information includes the average over the conditioning variables. In particular $C_{ef}$ is a number. Dependence on the choice of observed vertices is implicit. Write $\asymp_\beta$ for two inequalities up to positive factors depending only on $\beta$.

\begin{theorem}\label{thm:local}
For Gaussian disorder, any two distinct edges $e,f$ of one elementary square with all four edges present satisfy
\begin{equation}\label{eq:gaussian}
 a_e+a_f\asymp_\beta C_{ef}.
\end{equation}
For symmetric unit disorder, let $S$ be the set of edges incident to a vertex whose spin is not observed. For each $e\in S$,
\begin{equation}\label{eq:star}
 a_e\asymp_\beta\sum_{f\in S\setminus\{e\}} C_{ef}.
\end{equation}
\end{theorem}

A second coupling need not reveal anything about the first in a general observation problem. Even on a two-edge Ising path, observing both ends of the first edge reveals its spin product but gives no information about the coupling of the second edge, as one sees by summing over the last spin. The common vertex is observed in this example and there is no square. The lower estimates on pair information will use the local geometry.

\subsection{One coupling and the observation likelihood}

\begin{lemma}\label{lem:one}
For both laws,
\[
 F_e\asymp_\beta a_e,\qquad C_{ef}\le\min(F_e,F_f).
\]
\end{lemma}
\begin{proof}
Condition on the couplings off $e$. Set $J_e=0$ temporarily. Let $p_b$ be the probability of $U=b$, $m_b$ the mean of $X_e$ given $b$, and $m$ its mean without the observation, all at this reference value. For the actual coupling put $z=\tanh(\beta J_e)$. Reweighting by $1+zX_e$ gives
\[
 \mu(U=b)=p_b k_b,\qquad k_b=\frac{1+m_bz}{1+mz},\qquad
 \mu(X_e\mid b)-\mu X_e=(m_b-m)\frac{1-z^2}{(1+m_bz)(1+mz)} .
\]
Both $k_b$ and the factor on $m_b-m$ lie between $e^{-2\beta|J_e|}$ and $e^{2\beta|J_e|}$. Integrating $t_e$ in $J_e$ thus gives a quantity comparable to $\sum_b p_b(m_b-m)^2$.

The information for this fixed background is the sum with weights $p_b$ of the Jensen gaps of $s\log s$ on $k_b$, with expectation in $J_e$. To bound it from above, compare the observation laws to the reference law $(p_b)$ instead of their mixture. This adds the nonnegative relative entropy of the mixture from the reference. Since $\log s\le s-1$ and $\sum_b p_b(k_b-1)=0$, the resulting bound is
\[
 \sum_b p_b\,\E_{J_e}(k_b-1)^2
 \le C_\beta\sum_b p_b(m_b-m)^2,
\]
using $k_b-1=(m_b-m)z/(1+mz)$ and the exponential moments of $|J_e|$.

For the lower bound retain the Jensen gap conditional on $|J_e|\le1$, multiplied by the probability of this event. There the second derivative of $s\log s$ on the range of $k_b$ is at least $e^{-2\beta}$. The conditional variance of $z/(1+mz)$ is bounded below uniformly in $m$, since $J_e\in[-1,-1/2]$ and $J_e\in[1/2,1]$ have positive probability and their images are separated by at least $\tanh(\beta/2)$. This gives the other direction. Average over the background.

Finally, the inputs are independent. The conditional chain rule gives
\[
 C_{ef}=F_e-I(J_e;U\mid J_{-\{e,f\}}).
\]
All terms are finite since the observation has finite entropy. Exchange $e,f$ for the other inequality.
\end{proof}

The quantity $\beta^2 t_e$ is the Fisher information of the observed spins for the parameter $J_e$, with other couplings fixed. Indeed the derivative of the log probability of $b$ is $\beta(\mu(X_e\mid b)-\mu X_e)$, an instance of the observed score identity \cite{Louis}. Lemma~\ref{lem:one} compares this response after disorder averaging with the information for a full random input.

\subsection{A lower bound by mixed variation}

Fix the couplings off $e,f$ and write $x=\tanh(\beta J_e)$, $y=\tanh(\beta J_f)$. At $J_e=J_f=0$ use $\mu_0$ for the Gibbs measure and $p_b^0$ for the probability of $U=b$. Put
\[
 D(x,y)=\mu_0\big((1+xX_e)(1+yX_f)\big),\qquad
 N_b(x,y)=\mu_0\big((1+xX_e)(1+yX_f)\mid U=b\big).
\]
These polynomials have constant term one and degree at most one in each variable. At the actual couplings the probability of $b$ is $p_b^0 R_b$ with $R_b=N_b/D$. Write $\lambda$ for the product law of $x,y$, let $K=[-\tanh\beta,\tanh\beta]$, and use the normalized restriction of $\lambda$ to $K^2$ for the next $L^2$ norm. Denote by $\mathcal M$ the orthogonal projection onto the complement of functions of the form $g(x)+h(y)$. It subtracts both single-variable averages and adds back the overall average.

\begin{lemma}\label{lem:mixed}
Let $c_{ef}$ denote the pair information at the fixed background, still averaging over observations. Then
\begin{equation}\label{eq:mixed}
 c_{ef}\ge c_\beta \sum_b p_b^0\|\mathcal M\log R_b\|_2^2 .
\end{equation}
\end{lemma}
\begin{proof}
Put $Z_b=\int R_b\,d\lambda$. The posterior density of $x,y$ given $b$ relative to $\lambda$ is $p=R_b/Z_b$. Let $q$ be the product of its marginal densities. The envelope
\[
 e^{-2\beta(|J_e|+|J_f|)}\le R_b\le e^{2\beta(|J_e|+|J_f|)}
\]
bounds $Z_b$ above and away from zero uniformly. Integrating in either one of the variables also gives uniform upper and positive lower bounds on each marginal density on $K$. Thus $p,q$ are confined to a fixed compact subinterval of $(0,\infty)$ on $K^2$.

Relative entropy is the integral of $p\log(p/q)-p+q$, nonnegative pointwise. On $K^2$ this integrand dominates a positive constant times $(\log p-\log q)^2$ by uniform convexity of $s\log s$ there and the Lipschitz bound on the logarithm. The projection kills $\log q$ and the normalization constant. Since $\lambda(K^2)>0$, projecting, multiplying by $p_b^0 Z_b$ and summing over $b$ proves \eqref{eq:mixed}.
\end{proof}

\subsection{Gaussian couplings on an elementary square}

The next step detects a change in either single bond by the mixed variation in Lemma~\ref{lem:mixed}. For continuous inputs the mixed derivative of a log density is the local dependence function of Holland and Wang \cite{HW}. Product prior factors do not contribute to this derivative. We need a quantitative bound for a specific family of likelihoods.

\begin{lemma}\label{lem:det}
Use Gaussian inputs. Let $D=1+d_1 x+d_2 y+d_{12}xy$ and $N$ have the form of the two polynomials above, with possibly different underlying laws of the two signs. If $|\delta(D)|=|d_{12}-d_1d_2|\ge\eta>0$, then
\begin{equation}\label{eq:det}
 \|N-D\|_{\rm coeff}\le C_{\eta,\beta}\|\mathcal M\log(N/D)\|_2 ,
\end{equation}
where the left norm is Euclidean on coefficients.
\end{lemma}
\begin{proof}
The coefficient triples are moments of probability laws on two signs and form a compact set. All the polynomials are uniformly positive on $K^2$. If the right norm vanishes, $\log(N/D)$ is additive in $x,y$ throughout $K^2$, by the explicit projection formula, continuity and full support. Its mixed derivative vanishes in the interior. Since
\[
 \partial_x\partial_y\log D=\delta(D)/D^2 ,
\]
and likewise for $N$, the ratio $N/D$ must be constant, hence one.

The derivative in the numerator direction $H$ at $N=D$ is $\mathcal M(H/D)$, where $H$ has zero constant term. If this vanishes, differentiate the mixed derivative formula for $D+sH$ at $s=0$. We get
\[
 \delta' D-2\delta(D)H=0,
\]
where $\delta'$ is the scalar directional derivative of $\delta$. Thus $H=0$ as well.

If \eqref{eq:det} failed, take a sequence with $N\ne D$ on which the right norm divided by the left tends to zero. Pass to limits of both polynomials and of the normalized difference. By the first argument the two limiting polynomials must coincide. The uniform first-order expansion of the logarithm on $K^2$ then gives a unit vector in the kernel excluded by the second argument.
\end{proof}

\begin{proof}[Proof of \eqref{eq:gaussian}]
On $K^2$,
\[
 \mu(X_e\mid U=b)-\mu X_e=(1-x^2)\partial_x\log R_b
\]
by differentiation in the coupling. Each such difference, and the corresponding one for $f$, is bounded by $C_\beta\|N_b-D\|_{\rm coeff}$ using the uniform bounds on the polynomials. For a fixed background with $|\delta(D)|\ge\eta$, Lemmas~\ref{lem:mixed} and \ref{lem:det} give
\begin{equation}\label{eq:rectangle}
 \E_{e,f}\big[{\bf1}_{K^2}(x,y)(t_e+t_f)\big]
 \le C_{\eta,\beta} c_{ef},
\end{equation}
where the expectation integrates the two inputs.

We show that a fixed positive fraction of the response is seen on backgrounds of this kind. Let $H$ comprise all edges incident to any of the four vertices of the square, including the square edges. Fix the couplings outside $H$. With $J_e=J_f=0$ in the reference measure, set the two remaining square couplings to one and all other couplings in $H$ to zero. Both $X_e$ and $X_f$ have zero mean, as their endpoints are disconnected. Their product equals the product of the other two edge variables. Those two variables are independent with means $\tanh\beta$, by summation on the two-edge forest. Therefore $\delta(D)=\tanh^2\beta$.

Each of the three moments in $\delta(D)$ has partial derivatives bounded by $\beta$ in each coupling. Also $|H|\le16$. Taking small open intervals about the indicated background values leaves $\delta(D)\ge\eta=\tfrac12\tanh^2\beta$ uniformly in the exterior. Together with $|J_e|,|J_f|<1$ this specifies an open rectangle $\mathcal B$ of coupling values on $H$.

For $e$ we claim
\begin{equation}\label{eq:poly}
 \E_H t_e\le C_\beta\,\E_H[{\bf1}_{\mathcal B}t_e],
\end{equation}
uniformly in the fixed exterior. Put $z_i=\tanh(\beta J_i)$ throughout $H$. Now use a reference measure with every coupling in $H$ set to zero. Write $p_b^*$ for the reference probability of $b$, and $D_H,N_{H,b}$ for the reference expectations of $\prod_{i\in H}(1+z_i X_i)$ without and with conditioning on $b$. Set
\[
 P_b=D_H\partial_{z_e}N_{H,b}-N_{H,b}\partial_{z_e}D_H.
\]
Then
\[
 t_e=\sum_b p_b^*\,\frac{(1-z_e^2)^2 P_b(z)^2}{N_{H,b}D_H^3}.
\]
The factor on $P_b^2$ apart from $p_b^*$ is bounded below by a positive constant on $\mathcal B$. Everywhere it is at most $\exp(8\beta\sum_{i\in H}|J_i|)$, since $1-|\tanh u|\ge e^{-2|u|}$.

Each $P_b$ has degree at most two in each variable. On this finite-dimensional space the integral of $P^2$ over $\mathcal B$ with the Gaussian input controls the squared coefficient norm. Indeed the image of $\mathcal B$ has interior, so the Gram matrix is positive definite. The full integral with the exponential weight is bounded above by another constant times that norm squared, since $|z_i|\le 1$ and the exponential moments are finite. Only finitely many local geometries occur. Summing over $b$ proves \eqref{eq:poly}.

The same bound holds for $f$. Integrate \eqref{eq:rectangle} over the selected background intervals, then drop the background restrictions on the nonnegative information and average over the exterior. This proves $a_e+a_f\le C_\beta C_{ef}$. Lemma~\ref{lem:one} gives the reverse bound.
\end{proof}

\subsection{Symmetric signs at an unobserved vertex}

\begin{proof}[Proof of \eqref{eq:star}]
Fix all signs off $S$. Let $p_b^*$ be the probability of $U=b$ with the couplings on $S$ set to zero. For uniform signs $s$ on $S$ write $\ell_b(s)=\log(p_b(s)/p_b^*)$, with $p_b(s)$ the observation probability. Flipping the unobserved central spin gives $\ell_b(-s)=\ell_b(s)$. Its Walsh expansion therefore has only even supports. For each $e\in S$,
\begin{equation}\label{eq:parity}
 \E_s(D_e\ell_b)^2\le
 \sum_{f\in S\setminus\{e\}}\E_s(D_fD_e\ell_b)^2 .
\end{equation}
Indeed every contributing support on the left contains another coordinate besides $e$.

For each pair hold the other signs fixed. On the two-sign cube $\mathcal M=D_fD_e$. In \eqref{eq:mixed} the log baseline drops out under this projection, and $p_b^0$ is comparable with $p_b^*$ by bounded reweighting on at most four signs. Average over the other signs and apply \eqref{eq:parity}. This bounds $\sum_b p_b^*\E_s(D_e\ell_b)^2$ by a constant times the sum of the pair costs at this exterior.

For fixed other couplings the information in one sign is at most the average of the two directed relative entropies between its observation laws, by convexity in the second argument. This average is
\[
 \frac12\sum_b (p_b^+-p_b^-)(\log p_b^+-\log p_b^-),
\]
where the superscripts refer to the value of sign $e$. Both probabilities are comparable to $p_b^*$. By the mean value theorem for the exponential the display is at most $C_\beta\sum_b p_b^*(D_e\ell_b)^2$. Averaging gives $F_e\le C_\beta\sum_{f\in S\setminus\{e\}}C_{ef}$. Lemma~\ref{lem:one} and bounded degree complete both directions.
\end{proof}

\subsection{Consequences for the square}

Return to the geometry of Section~\ref{sec:first}. For each retained tile $A$ use $U=U_A$ in all costs below. For a tail $v\in A$, let $k_v$ be $C_{ef}$ for its up and right edges in the Gaussian case. For signs take $k_v$ to be the sum of $C_{ef}$ over all six unordered pairs at $v$. Define
\[
 \kappa_{r,L}=\frac{r^2}{V}\sum_A\sum_{v\in A} k_v,\qquad
 \kappa_r=\limsup_{L\to\infty}\kappa_{r,L}.
\]

\begin{corollary}\label{cor:pair}
For both coupling laws,
\[
 1+\kappa_{r,L}/r\asymp_\beta 1+\tau_{r,L}/r .
\]
Hence divergence of $\sum_{j\ge0}(1+\kappa_{2^j}/2^j)^{-1}$ suffices for absence of order.
\end{corollary}
\begin{proof}
For Gaussians, \eqref{eq:gaussian} gives comparison even without the additive one, as every up-right square is present. For signs each center is unobserved. Summing \eqref{eq:star} over a star counts each pair twice. Summing over centers in one tile counts each outgoing bond at least once, counts internal bonds twice, and adds $2r$ bonds entering through the left and lower sides. Each $a_e$ is at most one. The number of retained tiles is at most $V/r^2$, giving the claimed comparison. Take the upper limits at fixed $r$ and use Theorem~\ref{thm:main}.
\end{proof}

\paragraph{Relation to dependence of the whole disorder block.}
For $I=I_A$ and $B\subseteq I$ put $f(B)=I(J_B;U_A\mid J_{-B})$. For any split into disjoint children $B',B''$ the conditional chain rule and independence before observation give
\[
 f(B')+f(B'')-f(B)=I(J_{B'};J_{B''}\mid J_{-B},U_A).
\]
Summing over a binary partition tree down to singletons yields
\begin{equation}\label{eq:tree}
 \sum_{e\in I}F_e=f(I)+\Delta_A,\qquad
 \Delta_A=\sum_{B\ \mathrm{internal}}
 I(J_{B'};J_{B''}\mid J_{-B},U_A).
\end{equation}
The sum is the conditional dual total correlation of the couplings in $I$ given $U_A,J_{-I}$, in the terminology of Han and Austin \cite{Han,Austin}. The formula with mutual informations applies to continuous inputs as well. Each term is finite by the split identity. While $f(I)\le\Ent(U_A)\le12r\log 2$, the terms of $\Delta_A$ measure the extra cost of conditioning on other couplings.

For Gaussian disorder group the two outgoing edges at each tail as siblings. The sum over these sibling splits then has total cost $\sum_{v\in A}k_v$. By Theorem~\ref{thm:local} and Lemma~\ref{lem:one} it is comparable to the entire left side of \eqref{eq:tree}. Thus a bound for these pairs already controls the whole sum. For signs, the stars in Corollary~\ref{cor:pair} overlap and are not the last level of a single partition tree.

\section{A deterministic example with a large thermal response}\label{sec:example}

We now fix the signs of the couplings. Take a single free $n$-square with $n=3r$, let $A=\{r+1,\ldots,2r\}^2$, and let $U$ be the spins on the outermost layer of the $n$-square. Thus $T_A$ in \eqref{eq:thermal} uses the actual equilibrium law of that layer.

\begin{theorem}\label{thm:seam}
Let $h=\lceil 8\log n\rceil$. Divide the rows into consecutive horizontal bands of height $h$, merging a final remainder into the last band. Give all intraband edges sign $+1$. At each seam between successive bands, give the vertical edge in column $i$ sign $(-1)^i$. For each fixed finite $\beta\ge512$ and all sufficiently large $r$,
\begin{equation}\label{eq:example}
 T_A\ge c_\beta r(\lfloor r/h\rfloor-1),\qquad
 c_\beta=\big[2p_\beta(1-p_\beta)\big]^2,\qquad
 p_\beta=(1+e^{2\beta+1})^{-1}.
\end{equation}
For even $r$ one can take $c_\beta=0.99$.
\end{theorem}

Multiplying the spin in column $i$ and band $j$ by $(-1)^{ij}$ makes all vertical couplings positive and all horizontal couplings in band $j$ equal to $(-1)^j$. This relates the example to the horizontally translation-invariant layered interactions of \cite{WHZ}. The object in \eqref{eq:example} is a finite-square conditional variance with growing band widths. We work in the original signs.

The main difficulty is that the phases of neighboring bands can interact through the statistical weights of small excitations. To control this effect we compare the logarithms of two partition functions. A shift by one column pairs contributions in the interiors of intervals where a seam has reversed sign. We shift entire connected terms of a convergent expansion, keeping track of the unpaired terms at the ends. This avoids any need for a symmetry translating just one band of spins.

\subsection{Components in a band}

In each band draw dual edges across the intraband bonds whose endpoint spins differ. Use coordinates $(x,y)$ for the internal faces of a band of $m$ rows, with $1\le x<n$ and $1\le y<m$. Here $x$ is the gap between columns $x$ and $x+1$, and similarly for $y$. Each edge on the boundary of the band has its own dual terminal next to the corresponding face, on $x=0,n$ or $y=0,m$.

The resulting edge set has even degree at each internal face. Conversely this suffices to recover spins up to one common sign in the band. Indeed every closed path of primal edges has even crossing parity since the plaquettes generate the cycle space of the rectangle. One can eliminate rows of horizontal edges in succession by adding plaquette boundaries modulo two. The crossing parity along paths from a reference spin therefore defines a consistent spin configuration. Each connected dual component separately has even degree at the internal faces, since all occupied edges at a face belong to the same component.

Measure length by the number of dual edges. Call a component large if its length is at least $h$. Denote the collection of large components by $\mathcal B$ and their total length by $b$. For each large component choose its spin configuration with a specified corner spin positive. A shorter component cannot reach two opposite boundaries, since the distance between the corresponding terminal lines is at least $h$. On each side it misses, its spins are constant. The constants agree, since it misses at least one side in each direction and perpendicular sides intersect. Choose the common constant positive.

Consequently a short component can change spins on at most one seam row. To do so it must have a terminal on that row. Changed columns on the row lie in the horizontal projection of the dual component, including terminal coordinates. Indeed, if both lateral sides are missed, the changes lie between terminal gaps. If a lateral side is reached, the changes can extend to that end, which is then in the projection. The same statement with the coordinates exchanged applies to the leftmost column.

Multiply the spin configurations of the components in each band and then multiply by a free phase $\theta_j\in\{-1,1\}$ for band $j$. This parameterizes the spin configurations bijectively. At fixed phases, for the seam $s$ between bands $j$ and $j+1$, put
\[
 D_s=\theta_j\theta_{j+1},\qquad f_s(i)=D_s(-1)^i .
\]
The background weight without components, apart from a common intraband factor, is $\exp(\beta\sum_{s,i} f_s(i))$. For a collection of components of total length $k$, let $d_s(i)$ be the factor by which they change the seam spin product from $D_s$. The weight relative to the background is
\begin{equation}\label{eq:relative}
 \exp\Big(-2\beta k-2\beta\sum_{s,i:\ d_s(i)=-1} f_s(i)\Big).
\end{equation}

\begin{lemma}\label{lem:cost}
For $h\ge24$ the weight \eqref{eq:relative} is at most $\exp(-\alpha k)$, where $\alpha=\beta/2$. This holds for every subcollection with its own lengths.
\end{lemma}
\begin{proof}
Let $M_s$ count occupied terminal edges on the two horizontal boundaries facing seam $s$, and $M=\sum_s M_s$. The profile $d_s$ changes sign at most $M_s$ times. When $M_s\ge1$ it has at most $\lfloor M_s/2\rfloor+1\le M_s$ negative intervals, each contributing at worst $-1$ to the alternating sum. When $M_s=0$ a constant negative profile requires a large component in an adjacent band. At most $2b/h$ seams can be so affected.

Each of the $M$ terminals counted is attached to a distinct face, since bands have more than two rows. Each such face needs at least one more occupied incident edge by parity. Any other edge supplies at most two such incidences. Hence $M\le2(k-M)$, so $M\le2k/3$. The weight is bounded by $\exp(-2\beta(k/3-2b/h))\le \exp(-\alpha k)$.
\end{proof}

\subsection{A gas of short components}

At each seam $s$ add a row of markers $z_{s,x}$ for $0\le x\le n$. Join consecutive markers and connect each horizontal-boundary terminal on the seam to the marker in the same column. The augmented graph has degree at most eight and $O(n^2)$ vertices. For each short component take its support to be its dual vertices together with the markers in its full horizontal projection if it touches a seam. The support is connected, has size at most four times the component length and covers every seam position it changes.

Group short components by overlap of their supports, taking transitive closure. A polymer $P$ is one such connected group of mutually vertex-disjoint valid dual components. Its support is the union of their supports and $\ell(P)$ is their total length. It meets at most one seam, since distinct components in a group can overlap only on markers. Its markers on that seam form an interval. Polymers are compatible if their supports are disjoint. Compatible polymers give exactly the allowed configurations of short components. Their changes to seam products are on disjoint sets of sites.

Let $w_f(P)$ be the relative weight \eqref{eq:relative} for $P$, and write $Z_f$ for the sum over compatible polymer collections of the products of these weights, including the empty collection. This is the relative partition function with $\mathcal B$ empty at fixed phases. By Lemma~\ref{lem:cost}, $w_f(P)\le e^{-\alpha\ell(P)}$. With $\epsilon=10^{-4}$ we have
\begin{equation}\label{eq:small}
 \sup_z\sum_{P:\,z\in\operatorname{supp}P}e^{(3-\alpha)\ell(P)}\le\epsilon .
\end{equation}
Indeed, at most $e^{40l}$ polymers of length $l$ contain a given support vertex. For a connected support of size $a\le4l$ a tree tour from that vertex gives at most $8^{2a}$ choices. The induced graph has at most $4a$ edges. Specifying the occupied dual edges costs at most $2^{4a}$ choices and determines the polymer if valid. Summing over sizes gives at most $4l\,2^{40l}\le e^{40l}$. This count also bounds the number of individual large components of length $l$ containing a specified dual vertex. Since $\alpha\ge256$, the sum in \eqref{eq:small} is bounded by $\sum_{l\ge1} e^{-213l}$.

Fix a possible collection $\mathcal B$ of large components. Use $d$ now for its change profile alone and extend it by $d_s(0)=d_s(1)$. Mark $z_{s,x}$ whenever $0\le x<n$ and $d_s(x)\ne d_s(x+1)$. At most $b$ markers are marked. Call a polymer marked if it meets any of these markers.

For a polymer whose marker interval begins at $x$ on seam $s$, define $u(P)$ by using the alternating signs $d_s(x)f_s(\cdot)$ on that seam in its weight. For polymers meeting no seam put $u(P)=w_f(P)$. Always $u(P)\le e^{-\alpha\ell(P)}$. For an unmarked polymer, $d$ is constant on its marker interval, so $u(P)$ gives its exact contribution in the presence of $\mathcal B$. Denote the compatible partition sum with weights $u$ by $Z_u$.

Combine the large components and the marked polymers first and apply Lemma~\ref{lem:cost} to this entire subcollection. The unmarked polymers then contribute their individual weights $u$, since their changes on seams do not overlap those of marked polymers. Dropping exclusions with the fixed components and summing over subsets of marked polymers costs at most
\[
 \prod_{P\ {\rm marked}}\big(1+e^{-\alpha\ell(P)}\big)\le e^{\epsilon b}
\]
by \eqref{eq:small}. The denominator of the probability at fixed phases dominates its contribution with no large components. We obtain
\begin{equation}\label{eq:large}
 \Prob(\text{large components exactly }\mathcal B\mid\theta)
 \le e^{-\alpha b+\epsilon b}\,\frac{Z_u}{Z_f}.
\end{equation}
This use of the combined weight avoids an estimate of individual activities in a nonalternating background.

\subsection{Comparison of the logarithms}

Allow any sign profiles $d_s$ on $0,\ldots,n$ and define $u$ by the same leftmost-marker rule. Let $N$ count the endpoints of negative intervals of the profiles, two per interval including multiplicities and boundary endpoints.

\begin{lemma}\label{lem:logs}
Uniformly in these profiles and the phases,
\begin{equation}\label{eq:logratio}
 |\log Z_u-\log Z_f|\le 12\epsilon N+O(n^2\epsilon e^{-h/2}).
\end{equation}
\end{lemma}
\begin{proof}
We include the expansion estimate for completeness. For general background on the connected expansion of an abstract polymer gas see Fern\'andez and Procacci \cite{FP}. For either activity $v=w_f,u$, take ordered tuples $\mathcal C=(P_1,\ldots,P_q)$ with $q\ge1$, allowing repetitions. Let $L(\mathcal C)=\sum_i\ell(P_i)$. Form the overlap graph on the tuple positions, joining positions whose supports overlap. Put
\[
 A_v(\mathcal C)=\frac{\prod_i v(P_i)}{q!}
   \sum_{G}(-1)^{|E(G)|},
\]
where the sum is over connected spanning subgraphs of the overlap graph, with value one for a single position. Then
\begin{equation}\label{eq:connected}
 \log Z_v=\sum_{\mathcal C} A_v(\mathcal C),\qquad
 \sup_z\sum_{\mathcal C\ {\rm touching}\ z}
      |A_v(\mathcal C)|e^{2L(\mathcal C)}\le\epsilon.
\end{equation}
Here touching means that the union of supports contains $z$.

To prove the identity formally, insert a variable per occurrence, expand the pair exclusions and partition the labels by connected components. The partition function is the exponential of the connected series. Repeated polymers are excluded in the partition function by self-overlap. The absolute value of the signed graph sum is bounded by the number of spanning trees. Indeed, fix an edge order and group connected subgraphs by their greedy spanning tree, accepting edges in increasing order when they join different components. For a given tree the optional edges are exactly those later than every edge on their tree path. These choices are independent, so each group contributes zero or a sign.

For the bound in \eqref{eq:connected} mark a position covering $z$ and root the tree there. This replaces $1/q!$ by $1/(q-1)!$ after fixing the root label. With $a(P)=v(P)e^{2\ell(P)}$, the sums of weighted rooted labelled trees of height at most $t$ with fixed root polymer $P$, divided for each size by the factorial of the number of nonroot vertices, obey
\[
 R_0(P)=a(P),\qquad
 R_{t+1}(P)=a(P)\exp\Big(\sum_{Q\ {\rm overlapping}\ P} R_t(Q)\Big).
\]
Indeed one partitions the nonroot labels among the child subtrees and chooses one root label in each, dividing by the factorial of the number of children to forget their order. By \eqref{eq:small} the exponent in the recursion is at most $4\epsilon\ell(P)$ if $R_t(Q)\le e^{(3-\alpha)\ell(Q)}$ for every $Q$. This proves the same bound by induction for all heights. Sum over the root polymers covering $z$ and let $t$ increase to prove \eqref{eq:connected}. Since $q\le L(\mathcal C)$, absolute convergence extends to values of the auxiliary variable with modulus less than $e^2$, justifying the identity at one and the real logarithm.

Only connected unions of supports contribute. Such a union has at most $4L(\mathcal C)$ vertices. If it hits two seams then $4L(\mathcal C)\ge h$, by vertical distance in the augmented graph. Summing \eqref{eq:connected} over vertices bounds all these terms for both activities by the error term in \eqref{eq:logratio}. Tuples hitting no seam give identical terms.

Consider a tuple hitting just seam $s$. Let $[a,c]$ be the horizontal span of its entire support union. If it is inside a positive run of $d_s$, the terms agree. In a negative run $[p,q]$ use only the interior $[p+1,q-1]$ for pairing. For a tuple inside this interior with $c<q-1$, translate the whole tuple one column to the right. This bijects such tuples for $u$ with the tuples inside the interior with $a>p+1$ for $w_f$. Neither the translation nor its inverse touches column zero or $n$. There are no lateral terminals in these tuples. The component spins are positive on both lateral sides, and their changes between terminal gaps translate by one column. Lengths, marker intervals up to translation and the overlap graph are preserved. Alternation now gives $A_u(\mathcal C)=A_{w_f}(\mathcal C+1)$.

Each remaining term has in its span an endpoint $i$ of a negative run or a column within one of that endpoint. This includes short runs and runs reaching the free sides. Since the union has diameter at most $4L(\mathcal C)-1$, it contains a seam marker $z_{s,x}$ with $|x-i|\le4L(\mathcal C)$. By \eqref{eq:connected} the absolute contributions for each endpoint and each activity sum to at most
\[
 \epsilon\sum_{j\in\mathbb Z}e^{-|j|/2}<6\epsilon.
\]
Adding the two activities proves \eqref{eq:logratio}.
\end{proof}

\subsection{Reading the band phases from the rim}

\begin{proof}[Proof of Theorem~\ref{thm:seam}]
For the profile from $\mathcal B$ there are at most $b$ transitions and at most $2b/h$ affected seams. Thus $N\le2b+4b/h\le3b$. The error term in \eqref{eq:logratio} is $o(1)$ since $h\ge8\log n$. Combining \eqref{eq:large} with Lemma~\ref{lem:logs}, then summing over nonempty collections of large components and dropping exclusions, gives
\begin{equation}\label{eq:rare}
 \Prob(\mathcal B\ne\varnothing\mid\theta)
 \le e^{o(1)}\left[\exp\left(O(n^2)
   \sum_{l\ge h}e^{-(\alpha-37\epsilon-40)l}\right)-1\right]=o(1).
\end{equation}
We used the count after \eqref{eq:small} and $\alpha\ge256$. This bound is uniform in the phases, so it holds without conditioning on them.

Write $E_0$ for the event $\mathcal B=\varnothing$ and $X_{s,i}$ for the product across seam $s$ in column $i$. At fixed phases in $E_0$, deleting a prescribed polymer from a collection containing it gives an injection into all allowed collections. Its probability of occurrence is thus at most its weight. A change in $X_{s,i}$ relative to $D_s$ requires a polymer covering $z_{s,i}$. By \eqref{eq:small},
\begin{equation}\label{eq:phase}
 \Prob(X_{s,i}\ne D_s\mid\theta,E_0)\le\epsilon
\end{equation}
even for $i=1,n$.

If $n$ is even, reflection $i\mapsto n+1-i$ followed by a flip of every other band preserves the free Hamiltonian. It takes $X_{s,1}$ to $-X_{s,n}$. Thus $Y_s=(X_{s,1}+X_{s,n})/2$ is a centered rim observable bounded by one. Each endpoint product agrees with $X_{s,i}$ except on an event of probability at most $2\epsilon+o(1)$ by \eqref{eq:rare}--\eqref{eq:phase}. Hence
\[
 \Cov_\mu(X_{s,i},Y_s)\ge 1-4\epsilon-o(1).
\]
Cauchy--Schwarz after conditioning on $U$ gives
$\Var_\mu(\mu(X_{s,i}\mid U))\ge\Cov_\mu(X_{s,i},Y_s)^2$, eventually at least $0.99$.

For either parity, the weights of phases in $E_0$ are proportional to $\exp(\beta\sum_{s,i} f_s(i))Z_f$. Flip the phases of all bands strictly above seam $s$. This bijection exchanges the values of $D_s$ and reverses just that seam's $f_s$. The log background weight changes by at most $2\beta$ in absolute value. In Lemma~\ref{lem:logs} take $d=-1$ along just that seam and $+1$ elsewhere. Now $N=2$ and the log partition ratio changes by at most $24\epsilon+o(1)\le1$. Pairing the phase configurations gives
\[
 p_\beta\le p=\Prob(D_s=1\mid E_0)\le1-p_\beta.
\]
Using the two conditional means from \eqref{eq:phase} gives
\begin{equation}\label{eq:phasecov}
 \Cov_\mu(X_{s,i},D_s\mid E_0)\ge 4p_\beta(1-p_\beta)(1-2\epsilon).
\end{equation}

To detect even a small phase variance, let $M_j$ be the majority sign on the leftmost column of band $j$, choosing plus in a tie. In $E_0$ a short component can change at most its length many spins on that column. Indeed changes lie between terminal gaps, extending to an end only if the component reaches that horizontal boundary. Their total number is at most the vertical span of the component. Therefore $M_j\ne\theta_j$ requires total length at least $m/2$ among polymers touching a left terminal of this band of height $m$.

Let $\mathcal S_j$ be the set of such polymer types and $L_j$ the sum of the lengths of those present. Deleting any prescribed compatible subset bounds its inclusion probability by the product of its weights. Expanding the exponential in presence indicators, we obtain
\[
 \E_\mu(e^{L_j}\mid\theta,E_0)\le
 \prod_{P\in\mathcal S_j}\big(1+(e^{\ell(P)}-1)w_f(P)\big)
 \le e^{m\epsilon}
\]
by \eqref{eq:small} applied at the $m-1$ left terminals. Thus the probability of a wrong majority is at most $e^{-(1/2-\epsilon)m}=o(1)$ uniformly. For $Y_s=M_jM_{j+1}$, it follows that $\Prob(Y_s\ne D_s\mid E_0)=o(1)$. Only the two bands meeting the specified seam need be read correctly.

All variables have magnitude at most one. Substituting $Y_s$ for $D_s$ in \eqref{eq:phasecov} and removing the conditioning by \eqref{eq:rare} costs $o(1)$ in covariance. At fixed finite $\beta$, for sufficiently large $n$ this gives
\[
 \Cov_\mu(X_{s,i},Y_s)\ge 2p_\beta(1-p_\beta).
\]
The same conditional Cauchy--Schwarz bound as before yields the required variance. At least $\lfloor r/h\rfloor-1$ seams have upward tails in the $r$ core rows, since the merged last band is beyond the core for large $r$. Each has $r$ core columns. Summing proves \eqref{eq:example}.
\end{proof}

\paragraph{Scope of the example.}
Multiplying spins by fixed site signs and transforming incident couplings accordingly preserves $T_A$. Each bond product changes by a fixed sign and the observed rim configurations are relabelled bijectively. The connected square has $2^{n^2-1}$ distinct choices of vertex gauges modulo global reversal and $2n(n-1)$ edges. Under independent fair signs the entire orbit of the example therefore has probability $2^{-(n-1)^2}$. Since $T_A\le2r^2$, its contribution to the average in this free box is negligible. The example concerns a standalone square. The test in Theorem~\ref{thm:main} concerns typical disorder and the rims of boxes embedded in a larger system. Controlling the averaged response there, or equivalently the pair costs of Corollary~\ref{cor:pair} on the scale of the reciprocal series, remains the missing estimate.

\end{document}